\documentclass[11pt,a4paper]{article}
\usepackage[margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,xcolor,tikz}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={Arithmetic Resonance, Scattering, and Giant Read Periods in a Lorentz-Covariant Event-Ant Model},pdfauthor={T. daesaka}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ch}{\cosh}
\newcommand{\sh}{\sinh}
\newcommand{\thh}{\tanh}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\K}{\mathcal K}
\title{Arithmetic Resonance, Scattering, and Giant Read Periods in a Lorentz-Covariant Event-Ant Model}
\author{T. daesaka}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We introduce a collinear, timelike event-ant model on a common $1+1$-dimensional Minkowski plane. An ant reads the parity of signals reaching its current event by positive integer hops, emits a signal in its old frame, changes rapidity, and advances by one proper-time unit. For integer boost parameter $c=2\cosh\alpha\ge3$, the Lucas sequence $M_n=\sinh(n\alpha)/\sinh\alpha$ determines the single-ant drift and all phase-to-phase resonances of a candidate common drift. We give an exact arithmetic resonance criterion and count the resonant phase pairs, obtaining $H(r)=(2\log 2-1)r+O(\sqrt r)$ and universal noninterference at $r=2,4,8$. This yields a sufficient noninterference condition for arbitrary finite numbers of ants. For $c=6$, exact integer certificates classify all positive integer separation offsets for $2\le r\le25$ into eventual simple or macroperiodic read paths. We certify a family of least eventual read periods $3m[1+2\cosh((4m-2)\alpha)]$ for $c=3,\ldots,12$ and odd $m=3,\ldots,19$, including an 82-digit example, and two further offsets at $c=6$, $r=23$. Verification uses compressed event families, determinant congruences and exact parity counting rather than enumeration of the huge periods. For arbitrary $c\ge3$ and odd $m\ge3$ we prove the first two physical scattering events analytically, derive further candidate scattering locations and a minimal positive congruence for an intended terminal signal, and exclude inter-macroperiod self-interference in a general class of paths. The all-parameter realization of the giant-period family remains conjectural.
\end{abstract}

\section{Introduction}
A Langton ant is a deterministic walker whose next direction depends on a bit of memory modified by its passage. Langton introduced the underlying artificial-life setting in \cite{langton}. Gajardo, Moreira and Goles established computational complexity and universality results for the ordinary ant \cite{complexity}; symbolic read sequences on biregular graphs were studied in \cite{symbolic}. Multiple generalized ants with common spatial memory have also been investigated \cite{multiant}. These models are walks on spatial graphs. Here the memory is transported causally by persistent timelike signals, so visiting the same spatial coordinate is neither necessary nor sufficient for a read interaction.

Discrete Lorentz covariance has previously been formulated for quantum walks and quantum cellular automata \cite{arrighi}. Our model is classical, uses unit proper-time steps, and has neither a fixed spatial cellular lattice nor a quantum state. Covariance means covariance of an event and signal rule under simultaneous transformation of the reference frame and initial data, not invariance of a fixed lattice under the entire continuous Lorentz group. The arithmetic tools include the familiar strong divisibility and addition identities of Lucas sequences \cite{mcdaniel}; their application to this event rule yields the resonance criterion.

We distinguish three levels of result: a general analytic characterization of common-drift resonances; computer-assisted infinite-time classification on specified parameter sets; and analytic scattering results, including conditional geometry for subsequent macroperiod formation. We use \emph{read period} to mean the least positive period of the eventual binary sequence indexed by an ant's own event number. A framed periodic read path has a spacetime translation over a cycle. It is not a periodic state of the entire emitted signal field, and the two ants need not have the same translation or the same coordinate-time period.

\section{Event rule and arithmetic lattice}\label{sec:model}
Work in $\mathbb R^{1,1}$, with metric $-dt^2+dx^2$ and future unit timelike vectors
\[
 U_n=(\ch(n\alpha),\sh(n\alpha)),\qquad n\in\Z,\qquad \alpha>0,\quad c=2\ch\alpha\in\Z_{\ge3}.
\]
The turn parameter $r\ge2$ is integral. An ant's event is $(X,g)$, where $g$ is its current (even integer) frame label. It reads
\begin{equation}\label{eq:read}
 b(X)=\sum_{(Y,f)\,\text{emitted}}
 \ind\{X=Y+hU_{f+r+1}\text{ for some }h\in\Z_{>0}\}\pmod 2.
\end{equation}
The sum counts individual earlier emissions with multiplicity. Each emission persists at all positive integer hops. An event releases the signal $U_{g+r+1}$ in its old frame and updates by
\begin{equation}\label{eq:move}
 g'=g+2-2rb(X),\qquad X'=X+U_{g'}.
\end{equation}
The bit $0$ is white, $1$ black. Coincident events read the same old parity and release separately; zero hops are forbidden. Initially there are no signals. Time increments on each worldline are at least one in any inertial frame; with finitely many ants only finitely many events occur before a fixed finite time. Chronological construction is therefore well defined. Spacelike scheduling cannot affect the result because all allowed hops are timelike, and equal-time events cannot exchange a positive hop. Translating and applying a proper orthochronous Lorentz transformation to every event and frame vector preserves the rule. The model embeds into a common timelike two-plane of $3+1$ Minkowski spacetime; our results concern this collinear sector.

Set $s=\sh\alpha$, and define
\begin{equation}\label{eq:lucas}
 M_n=\frac{\sh(n\alpha)}s,\qquad C_n=2\ch(n\alpha),\qquad
 M_0=0,\quad M_1=1,\quad M_{n+1}=cM_n-M_{n-1}.
\end{equation}
Extend $M_n$ by $M_{-n}=-M_n$. In coordinates $(T,Z)=(2t,x/s)$, $U_n=(C_n,M_n)$ lies in the integer lattice
\[
 \Lambda_c=\{(T,Z)\in\Z^2:T-cZ\equiv0\pmod2\}.
\]
In integral coordinates $((T-cZ)/2,Z)$ the vector $U_n=(-M_{n-1},M_n)$ is primitive. Consecutive vectors form a unimodular basis of this lattice; boosts by integral multiples of $\alpha$ preserve it. A lattice vector parallel to $U_n$ has integer coefficient in that direction.

We use the identities
\begin{align}
 U_p+U_{p+2}+\cdots+U_{p+2(j-1)}&=M_j U_{p+j-1},\\
 M_{a+b}&=M_aM_{b+1}-M_{a-1}M_b,\qquad M_{2a}=C_a M_a,\\
 \gcd(M_a,M_b)&=M_{\gcd(a,b)}\quad(a,b\ge0).
 \label{eq:gcd}
\end{align}
The first two lines follow by exponentials or recurrence. For strong divisibility, adjacent terms are coprime by the recurrence; the addition formula then gives Euclidean reduction of indices. Monotonicity gives $M_a\mid M_b$ iff $a\mid b$ for $a\ge1,b\ge0$. Also $M_j^2<M_{2j}$ for $j>0$, because $M_j/C_j=\thh(j\alpha)/(2s)<1$.

\section{Exact phase resonances and isolated drift}\label{sec:res}
Let $P_j=\sum_{h=1}^j U_{2h}=M_jU_{j+1}$. An isolated candidate starting at $(0,0)$ reads $r$ whites, reaches $D_0=P_r=M_rU_{r+1}$ and reads black there, each further $r$ reads reproducing the frame with another displacement $D_0$. In the rest frame of $D_0$ put
\[
 Q_j=M_jU_{j-r},\qquad 0\le j<r .
\]
These are positions relative to the first event of a cycle. The initial phase-zero ray is stationary in this frame. Later phase-zero black events have frame $2r$, while nonzero phase $j$ has frame $2j$. Their emitted relative directions are $U_{2r}$ and $U_{2j}$, respectively. All positions have nonpositive spatial coordinate; the phase-zero black emissions travel rightward from zero and cannot intersect them.

\begin{theorem}[Phase resonance criterion]\label{thm:res}
For $1\le j<r$, $0\le q<r$, a positive integer hop from phase $j$ to the spatial coordinate of phase $q$ exists iff
\begin{equation}\label{eq:hop}
 h_{jq}=\frac{M_{q-j}M_{q+j-r}}{M_{2j}}\in\Z_{>0}.
\end{equation}
Equivalently the pairs are
\begin{equation}\label{eq:pairs}
 1\le j\le\floor{r/3},\qquad q=r-(2a+1)j,\quad a\ge1,\quad 0\le q<j,
\end{equation}
and the reflected target $r-q$ whenever $q>0$. The time difference offset required in the drift frame is the integer
\begin{equation}\label{eq:delay}
 d_{jq}=\frac{M_{q-j}M_{q-j-r}}{M_{2j}},\qquad 0<\abs{d_{jq}}<M_r.
\end{equation}
\end{theorem}
\begin{proof}
The phase difference is $Q_q-Q_j=M_{q-j}U_{q+j-r}$. Spatial matching gives \eqref{eq:hop}, and the time of sender plus hop minus the target phase time gives \eqref{eq:delay} by the addition formula. The difference vector is spatially zero and in $\Lambda_c$ in the rest frame, so its doubled time is even and $d_{jq}$ integral.

If $2j$ divides either index in the numerator of \eqref{eq:hop}, then $M_{2j}$ divides the product. If neither index is divisible, both gcds with $M_{2j}$ are at most $M_j$ by strong divisibility, so their product is at most $M_j^2<M_{2j}$. Zero terms give no positive hop. If $j>r/2$, neither nonzero index can be a multiple of $2j$. For $j\le r/2$, positivity requires $q<j$ or $q>r-j$. For $q<j$, the only index that can be divisible by $2j$ is $q+j-r$, giving \eqref{eq:pairs}; the other region is its reflection. Nonnegative $q$ forces $j\le r/3$.

For a lower target $q<j$,
\[
 0<d_{jq}\le\frac{M_j M_{r+j}}{M_{2j}}=\frac{M_{r+j}}{2\ch(j\alpha)}<M_r
\]
because $\thh(j\alpha)<\thh(r\alpha)$. For the upper target, put $z=q-j$. Then $|d|=M_zM_{r-z}/M_{2j}$ and
$\abs d/M_r\le\thh(r\alpha/2)/(2\sh(2j\alpha))<1$, using the product of hyperbolic sines.
\end{proof}

\begin{corollary}[Isolated periodic drift]\label{cor:single}
For every $c\ge3,r\ge2$, the initially memory-free isolated ant has read sequence $0^r(10^{r-1})^\infty$. Each cycle repeats its frame and translates by $D_0$.
\end{corollary}
\begin{proof}
The path obeys \eqref{eq:move}. Its origin ray reaches precisely the later phase-zero events, at integer hops $nM_r$. Other phase-zero rays cannot reach the path, and nonzero phase-to-phase hits on the same orbit require $d_{jq}\equiv0\pmod{M_r}$, excluded by Theorem~\ref{thm:res}. These facts include the initial truncated cycle. The candidate therefore has correct reads and is the unique orbit. The limiting word has one black per $r$ reads, so its least period is $r$.
\end{proof}

\begin{theorem}[Resonance count]\label{thm:count}
The number of ordered geometric resonant phase pairs is
\[
 H(r)=2\sum_{1\le j\le r/3}\ind\{\floor{r/j}\text{ odd}\}
      -\sum_{\substack{j\mid r\\r/j\ge3\text{ odd}}}1.
\]
It vanishes exactly at $r=2,4,8$ and satisfies $H(r)=(2\log 2-1)r+O(\sqrt r)$.
\end{theorem}
\begin{proof}
For each $j\le r/3$ there is one lower target iff $\floor{r/j}$ is odd. Its reflection is included unless the remainder is zero. For odd $r\ge3$ use $j=1$, for $r=6$ use $j=2$, and for $r\ge9$ use $j=\floor{r/3}$, whose remainder is at most two and strictly smaller than $j$. Directly checking the remaining cases gives the stated zeros. Group the first sum by odd quotient $h\ge3$, each complete group having size $\floor{r/h}-\floor{r/(h+1)}$. For $h\le\sqrt r$ this is $r/(h(h+1))+O(1)$; larger quotients correspond to $O(\sqrt r)$ indices. The coefficient is $\sum_{h\ge3,\,h\text{ odd}}(1/h-1/(h+1))=\log2-1/2$. The divisor count in the second sum is at most $2\sqrt r$.
\end{proof}

\section{Common drift of finitely many ants}\label{sec:multi}
The initial data are A at $(0,0)$ and additional ants at events $k_iU_{r+1}$ with frame $2r$, each $k_i>0$ an integer. The candidate has each additional ant begin on the stationary origin ray and read black. Set $k_0=0$ for A, with its initial phase zero white. Coincident positive offsets are allowed. Define
\begin{equation}\label{eq:K}
 \K_{c,r}=\{\pm d_{jq}\pmod{M_r}:(j,q)\text{ satisfies Theorem~\ref{thm:res}}\}.
\end{equation}
A ray from phase $j$ of ant $i$ in cycle $p$ to phase $q$ of ant $i'$ in cycle $n$ requires
\begin{equation}\label{eq:threshold}
 n-p=\ell=\frac{k_i-k_{i'}+d_{jq}}{M_r}\in\Z,\qquad n\ge\max(0,\ell).
\end{equation}
The bound implements the actual one-sided initialization, not a two-sided infinite orbit.

\begin{theorem}[Noninterference and its universal cases]\label{thm:multi}
For any finite number $N$ of ants, if $k_i-k_{i'}\pmod{M_r}\notin\K_{c,r}$ for all $i\ne i'$, the common-drift candidate holds for all time. For $r=2,4,8$ this holds for every positive-offset initialization described above. For every other $r\ge2$, some two-ant positive-offset initialization fails to retain the candidate.
\end{theorem}
\begin{proof}
The condition removes every nonzero phase cross hit by \eqref{eq:threshold}. The common stationary origin ray supplies the black phase-zero reads, and self-contributions are covered by Corollary~\ref{cor:single}. For the converse choose a lower target $q<j$ and a sufficiently large $k>0$ with $k\equiv-d_{jq}\pmod{M_r}$. Its C-to-A threshold is strictly positive. Delays to a fixed lower $q$ are strictly increasing in $j$, since they are proportional to
\[
 \frac{\sh((j-q)\alpha)}{\sh(j\alpha)}
 \frac{\sh((r+j-q)\alpha)}{\ch(j\alpha)},
\]
whose factors are nondecreasing and strictly increasing, respectively. No upper reflected target equals $q<r/2$. Among C-to-A hits with this target and congruence the first threshold is unique, and changes the candidate parity, if it has not changed earlier elsewhere.
\end{proof}
For a fixed initialization, even if the sufficient avoidance condition fails, the XOR of finitely many threshold functions \eqref{eq:threshold} at every target phase decides validity of the common-drift candidate. Cancellation is allowed. Since $\abs{\K_{c,r}}\le2H(r)$, independent uniformly sampled positive-offset residues (with $k_0=0$) give the lower bound
\[
 \Pr(\text{permanent candidate})\ge
 \max\{0,1-\tbinom N2\,2H(r)/M_r\}.
\]
This follows by the union bound. For fixed $c$, if $N=o(\sqrt{M_r/r})$ as $r\to\infty$ the bound tends to one. It is not a long-time transport or post-scattering probability.

\section{The giant-period family}\label{sec:giant}
Consider the scattered family $r=3m$, $m$ odd, $m\ge3$, $k=M_m$. Define
\begin{equation}\label{eq:macro}
 L=C_{4m-2},\quad P=3m(1+L),\quad D_A=M_rU_{m+3},\quad
 G=M_r(U_{3m+1}+LU_{3m+3}).
\end{equation}
\begin{theorem}[Certified giant read periods]\label{thm:giant}
For every integer $3\le c\le12$, odd $3\le m\le19$, and integer $z\ge0$, the two-ant initial offset $k=M_m+zM_r$ produces the eventual paths: A has least read period $r$ and translation $D_A$; C has least read period $P$ and translation $G$ given by \eqref{eq:macro}. This is a computer-assisted theorem for the finite set of $90$ pairs $(c,m)$, each covering infinitely many positive offsets. It does not assert the result for all $c,m$.
\end{theorem}
The verification proving this theorem is in Section~\ref{sec:cert}. We first describe the shape and synchronization of the giant cycle. Start immediately after a forced terminal black at frame $2r$. The first $r$ events have frames $2,4,\ldots,2r$ and are white. The next $L$ blocks of length $r$ start with the ordinary black at frame $2r+2$; only the final white at frame $2r$ of the last block is replaced by a black. The next frame is again $2$. Summing unit steps gives $G$ of \eqref{eq:macro}; the word is
\begin{equation}\label{eq:word}0^r(10^{r-1})^{L-1}10^{r-2}1.\end{equation}
The gap between consecutive black reads is $r$ except for a single gap $r+1$ and a single gap $r-1$ per macroperiod (Fig.~\ref{fig:gap}). A shorter repeating word would have more than one occurrence of the $r+1$ gap in this cycle. Hence the least read period is $P$.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
 \draw[gray!70,thick] (0,0)--(11,0);
 \foreach \x in {0,2.35,4.25,7.35,9.2,11}{\fill[black] (\x,0) circle (2.5pt);}
 \node[above=5pt] at (0,0) {terminal black};
 \node[above=5pt] at (4.25,0) {ordinary black};
 \node[above=5pt] at (11,0) {terminal black};
 \draw[<->] (0,-.4)--(2.35,-.4) node[midway,below] {$r+1$};
 \draw[<->] (2.35,-.4)--(4.25,-.4) node[midway,below] {$r$};
 \node at (5.8,-.42) {$\cdots$};
 \draw[<->] (7.35,-.4)--(9.2,-.4) node[midway,below] {$r$};
 \draw[<->] (9.2,-.4)--(11,-.4) node[midway,below] {$r-1$};
 \draw[<->,blue!60!black] (0,-1.15)--(11,-1.15) node[midway,below] {least read period $r(L+1)$};
\end{tikzpicture}
\caption{Black-read gaps in one giant period (\emph{event-index} schematic, not Minkowski coordinate time). Intermediate reads are white.}
\label{fig:gap}
\end{figure}

\begin{lemma}[Translation synchronization]\label{lem:sync}
For any positive integer $m$ and admissible boost, $G=M_r[C_{2m-2}U_{m+3}+U_{7m+1}]$.
\end{lemma}
\begin{proof}
The identity $C_aU_b=U_{b+a}+U_{b-a}$ gives $LU_{3m+3}=U_{7m+1}+U_{5-m}$. Combining $U_{3m+1}+U_{5-m}$ proves the result.
\end{proof}
Thus a ray from an A phase of frame $4m$, directed along $U_{7m+1}$ to a terminal C event, is synchronized to the next macroperiod by advancing the emitter by $C_{2m-2}$ of its cycles and increasing the hop by $M_r$. The identity alone does not prove existence of the ray from the initial condition or exclusion of competing rays.

\begin{table}[ht]
 \centering\small
 \begin{tabular}{rrrr}
 \toprule
 $m$&$r$&$P$ ($c=6$)&$\log_{10}P$ ($c=12$)\\
 \midrule
 3&9&407151675&11.72\\
5&15&903682622892045&20.55\\
7&21&$1.6848\times10^{21}$&29.30\\
9&27&$2.8848\times10^{27}$&38.02\\
11&33&$4.6954\times10^{33}$&46.72\\
13&39&$7.3898\times10^{39}$&55.40\\
15&45&$1.1355\times10^{46}$&64.07\\
17&51&$1.7138\times10^{52}$&72.73\\
19&57&$2.5508\times10^{58}$&81.39\\
 \bottomrule
 \end{tabular}
 \caption{Representative least read periods of Theorem~\ref{thm:giant}; all exact decimal integers for the 90 pairs are in the supplement. The $c=12,m=19$ period has 82 digits.}
 \label{tab:period}
\end{table}

\section{Analytic scattering before the giant period}\label{sec:transient}
We give statements valid beyond the finite certificate range. They refer to the unshifted representative $k=M_m$, $r=3m$. The first two \emph{physical} scatterings are departures from the actual isolated-drift candidates, not corrections to an arbitrary trial word in a search program.

\begin{lemma}[Separated delay ranges]\label{lem:delaybounds}
For a lower resonance $(j,q)$ in \eqref{eq:pairs}, put $d=d_{jq}$ and
\[
 u=\frac{M_{r-j-q}M_{j+q}}{M_{2j}}.
\]
If $q>0$, $u$ is the magnitude of the reflected target delay; otherwise it is an auxiliary quantity. Then
\begin{align}
 d+u&=M_{r-2q},&
 M_{r-2j}-u&=\frac{M_{j-q}M_{r-3j-q}}{M_{2j}}\ge0,\\
 M_{r-2j-1}&<u\le M_{r-2j},&
 M_{r-2q-1}&<d<M_{r-2q}.
\end{align}
\end{lemma}
\begin{proof}
The first two identities follow by the hyperbolic sine product difference; $r-3j-q\ge0$. Put $\lambda=e^\alpha\ge(3+\sqrt5)/2$, $n=r-2j$. Then
\[
 \frac{u}{M_n}=
 \frac{(1-\lambda^{-2(r-j-q)})(1-\lambda^{-2(j+q)})}
 {(1-\lambda^{-4j})(1-\lambda^{-2n})}
 \ge(1-\lambda^{-2})^2>\lambda^{-1}>\frac{M_{n-1}}{M_n}.
\]
Finally $u\le M_{r-2j}\le M_{r-2q-2}$ and $M_{r-2q}-M_{r-2q-2}>M_{r-2q-1}$ by the recurrence.
\end{proof}

\begin{theorem}[First scattering]\label{thm:first}
For every integer $c\ge3$ and $m\ge1$ with $r=3m$ and $k=M_m$, both ants retain their common-drift candidate until A reaches $D_0$. Its normally black read there switches to white by a single extra emission from C's phase $m$ in cycle zero.
\end{theorem}
\begin{proof}
Here $j\le m,q\le m-1$. Lemma~\ref{lem:delaybounds} excludes $d=k$, and $u=k$ would require $j=m,q=0$ when the reflected phase is absent. Also $u=M_r-k$ is impossible since $u\le M_{r-2}<M_r-k$. Finally $d=M_r-k$ requires $q=0,j=m$, and has this value because $u=M_m$ there. The only phase resonance compatible with $\pm k$ is therefore C-to-A, $j=m,q=0$, with threshold $(k+d)/M_r=1$. Directly,
\[
 D_0-(kU_{r+1}+P_m)=kU_{5m+1}.
\]
The ray is a positive integral hop in the required direction. A's origin signal and this signal give even parity at the first normally black read. There are no earlier affected reads.
\end{proof}

After that white read A joins the isolated candidate from its earlier event $P_1$ with frame $2$, whose high-drift displacement is $D_H=M_rU_{r+3}$. Use phases
\[
 X_A=P_a+nD_H,\quad 1\le a\le r,\ n\ge1,
\]
with frame $2r+2$ at $a=1$, and $2a$ otherwise. For C retain $X_C=kU_{r+1}+P_l+pD_0$, $0\le l<r,p\ge0$.

\begin{theorem}[Second scattering]\label{thm:second}
For every integer $c\ge3$ and odd $m\ge3$, the next physical departure from these candidates is a white-to-black switch of A at
\begin{equation}\label{eq:A2} X_2=P_{2m}+(M_{2m}/c)D_H,\qquad g=4m .\end{equation}
The signal is from C's phase $m$ in cycle $M_{2m-2}/c$ with hop $M_r$. The number of A reads after the first scattering through this event is $r(M_{2m}/c-1)+2m$.
\end{theorem}
\begin{proof}
In the C drift frame every high-drift A position has strictly positive spatial coordinate:
\[
 x_A=nM_r\sh(2\alpha)+M_a\sh((a-r)\alpha)
 \ge nM_r\sh(2\alpha)-\frac{\ch(r\alpha)-1}{2s}>0.
\]
All high-drift A emissions also point rightwards in this frame, while the C candidate stays at $x\le0$. Hence such emissions cannot reach C. Earlier A emissions are those of Theorem~\ref{thm:first}, with no unexpected A-to-C hits. A's stationary origin ray cannot reach the positive-$x$ A path, whose own isolated reads are covered by Corollary~\ref{cor:single}. We need only examine C-to-A hits.

For $l\ge1$ the equation is $P_a+nD_H-(kU_{r+1}+P_l+pD_0)=hU_{r+2l+1}$. Its determinant with the emitted direction modulo $M_r$ requires
\begin{equation}\label{eq:secondcong}
 M_{a-l}M_{r-a+l}\equiv kM_{2l}\pmod{M_r}.
\end{equation}
From the recurrence $M_{r-d}\equiv-M_{r+1}M_d$ and $M_{r+1}^2\equiv1\pmod{M_r}$. Reducing \eqref{eq:secondcong} modulo $M_m$ requires $M_m\mid M_d^2$, $d=a-l$. If $m\nmid d$, strong divisibility gives $\gcd(M_m,|M_d|)\le M_{\floor{m/2}}$, whose square is smaller than $M_m$. Thus $d=0,\pm m,\pm2m$.

Write $R=M_r/M_m=C_m^2-1$. Both $R>M_m^2$ and $R>2M_{2m}$ follow from $s\ge\sqrt5/2>1$ and $C_m^2-1=4\sh^2(m\alpha)+3$, using $4\sh(m\alpha)(\ch(m\alpha)-\sh(m\alpha))<2$. For $d=0$, \eqref{eq:secondcong} requires $R\mid M_{2l}$, impossible because odd $r$ implies $\gcd(M_r,M_{2l})=M_{\gcd(r,l)}\le M_m$. For the four nonzero $d$'s the product is congruent to $M_mM_{2m}$ modulo $M_r$. Hence $M_{2l}\equiv M_{2m}\pmod R$. Unless $l=m$ or $2m$, the difference $M_{2l}-M_{2m}=C_{l+m}M_{l-m}$ has gcd with $M_r$ at most $M_m^2$ (use $C_i\mid M_{2i}$, odd $r$, and neither $l+m$ nor $l-m$ divisible by $r$). Thus $R$ cannot divide it. At $l=2m$ the difference is congruent to $-2M_{2m}$ modulo $M_r$, excluded by the strict bound. Consequently $l=m$ and $a=2m$ or $3m$.

At $a=2m$, $P_{2m}-P_m-kU_{r+1}=0$. At $a=3m$ the difference is $kU_{5m+1}$ by Theorem~\ref{thm:first}. In either case the determinant yields
\[
 nM_{2m-2}=pM_{2m}.
\]
Since $\gcd(M_{2m-2},M_{2m})=M_2=c$, the first positive $n$ is $n_*=M_{2m}/c$ with $p_*=M_{2m-2}/c$. The $a=2m$ hop is $M_r$ by $M_{2m}U_{r+3}-M_{2m-2}U_{r+1}=cU_{5m+1}$. The $a=3m$ event in this cycle is later.

For C's phase-zero emission $U_{3r+1}$, determinant reduction modulo $M_r$ using $M_{j+2r}\equiv M_j$ requires $m\mid a$. For $a=m,2m$, it would require $R\mid M_{2m}$; only $a=r$ remains. In the C rest frame the spatial equation then gives $h=nc/C_r$; odd $r$ implies $C_r/c$ integral, so the first positive integer hop requires $n\ge C_r/c>M_{2m}/c$. Thus no such ray hits earlier. This proves \eqref{eq:A2} and the count of $n_*-1$ full cycles and $2m$ phases.
\end{proof}

\subsection{Further candidate scatterings (conditional)}
After the black at \eqref{eq:A2}, suppose A takes $m$ low-rapidity steps up to frame $0$ (the first step after that black and $m-1$ whites). The candidate endpoint is
\begin{equation}\label{eq:X0}
 X_0=X_2+M_mU_{1-m}=(M_{2m+2}/c)D_0.
\end{equation}
Indeed $M_{2m+2}U_{r+1}-M_{2m}U_{r+3}=cU_{m+1}$ and $P_{2m}+M_mU_{1-m}=M_rU_{m+1}$ by the contiguous sum identity. The frame-zero ray from $X_0$ is stationary in C's drift frame. Its first prospective hit at C's phase zero is at $X_3$, at hop $k$; it cancels the original stationary ray. If A reads whites up to its proposed frame-$4m$ correction at $X_4$, then
\begin{equation}\label{eq:X3X4}
 X_3=X_0+kU_{r+1},\quad X_4=X_0+P_{2m},\quad X_4-X_3=P_m.
\end{equation}
In the observed trajectories C's black at $X_3$ switches to white and A's candidate black at $X_4$ is white; the subsequent proposed displacements are $D_H$ for C and $D_A$ for A. Exclusions of all competing rays between $X_2$ and $X_4$ have not been proved for arbitrary $c,m$; the identities here are conditional geometry.

\begin{proposition}[First intended terminal ray in the proposed stage]\label{prop:term}
Assuming those proposed drifts, let $X_3+ND_H$ be a C terminal event ($N>0$) and $X_4+nD_A$ an A frame-$4m$ emission ($n\ge0$). The first positive $N$ admitting a positive integer hop along $U_{7m+1}$ is the least positive solution of
\begin{equation}\label{eq:N}
 N\equiv(F/c)(B/c)^{-1}\pmod{A_*/c},\quad
 B=M_{4m-2},\quad A_*=M_{6m-2},\quad F=kC_r=M_{4m}-M_{2m}.
\end{equation}
\end{proposition}
\begin{proof}
The determinant of $X_3+ND_H-X_4-nD_A$ with $U_{7m+1}$ gives $BN-A_*n=F$. Strong divisibility yields $\gcd(B,A_*)=M_2=c$; also $c\mid C_r$ because $r$ is odd. Thus the inverse in \eqref{eq:N} exists. For the least positive solution $n=(BN-F)/A_*\ge0$ because it is integral and $F<A_*$. The determinant with $U_{m+3}$ of $-P_m+ND_H$ is positive, so the hop is positive. Its coefficient is integral by lattice primitivity. This proves the first hit of this particular type. It is not an exclusion of every other ray type; all $90$ retained case-by-case audits agree with \eqref{eq:N}.
\end{proof}

\section{Intrinsic macroperiod consistency}\label{sec:self}
We isolate the self-interference part of the macroperiod proof. It is independent of how another ant supplies the terminal switches.

\begin{lemma}[No inter-macroperiod self-interference]\label{lem:self}
For any $c\ge3$, $r\ge2$ and integer $L>\ch(2\alpha)\coth(2\alpha)$, take the repeating framed path of \eqref{eq:word}, with an external flip from white to black at each terminal. In the absence of any earlier transient memory or additional signals, its own emissions give the isolated intrinsic read pattern: no self-emission from an earlier macroperiod affects a read in a later macroperiod.
\end{lemma}
\begin{proof}
Take the high-drift frame $U_{r+3}$, with the external black terminal at the origin, frame $2r$. Put $S_j=\sh(j\alpha)$,
\[
 W=M_r\sh(2\alpha)=S_{r+1}+S_{r-1},\qquad T_{\rm low}=M_r\ch(2\alpha).
\]
The next terminal is at $(T_{\rm low}+LM_r,-W)$. For $1\le j\le r$, the low white phase has position $M_jU_{j-r-2}$, so $x=-M_jS_{r+2-j}\le-S_{r+1}$ by minimizing the hyperbolic sine product at its endpoints. The high block starts with a black at $x=-S_{r+1}$; excursions are in $[-S_{r+1}-B_0,-S_{r+1}]$ with $B_0=(\ch(r\alpha)-1)/(2s)<W$. Every nonterminal point in the next macroperiod is at $x\le-W-S_{r+1}$. High-block rays move rightwards, so they cannot reach these positions from the previous high block. At the next terminal the isolated usual high period would read white, hence none of its high-block rays reach it by Corollary~\ref{cor:single} and Theorem~\ref{thm:res}; terminals two or more macroperiods later are at $x\le-2W$, strictly to the left of every such ray's emission point.

The first low-phase emission, at frame $2$, is stationary in the high-drift frame at $-S_{r+1}$; it cannot hit any point from the next terminal onwards. Every other low-phase ray, including that of the initial terminal, travels rightwards at speed at least $\thh(2\alpha)$. Its emission point has $x\ge-T_{\rm low}$, whereas later macroperiod points have $x\le0$. The maximum positive spatial displacement is thus at most $T_{\rm low}$ and the elapsed time is at least $LM_r$. The assumed inequality on $L$ excludes every such hit.

Within a macroperiod the low first white at frame $2$ begins an isolated path of drift $M_rU_{r+3}$, truncated at the proposed terminal white. The initial terminal's own rightward ray cannot hit the strictly leftward positions. Corollary~\ref{cor:single} establishes the intrinsic bits, and the preceding exclusions remove every older macroperiod emission. The external signal is still needed to flip the terminal.
\end{proof}
The $L=C_{4m-2}$ in the giant-period family satisfies the bound. A common shift of rapidity labels simply boosts the proof; it also covers the shifted shape for $r=23$ below. This lemma does not exclude leftover signals from the actual finite prefix or undesired cross signals from other ants.

\section{Arithmetic certificates for infinite tails}\label{sec:cert}
To verify a candidate event trajectory, two obligations suffice: geometry (correct initial events, frame updates and successors) and the parity of every proposed read. Chronological uniqueness then establishes the true orbit, including its infinite tails. The code and exact compressed records accompanying this paper implement these obligations using arbitrary-precision integer coordinates, not floating-point comparisons.

\subsection{One-index blocks and parity counting}
An event block is $(X,D,N,g,b,i)$ representing $X+nD$, $0\le n<N$ with fixed frame, bit and ant index. Here $N$ is a positive integer or $\infty$. The emitted direction is $v=U_{g+r+1}$. A finite prefix is a finite union of finite blocks; a simple infinite tail has $r$ blocks per ant.

For a receiver $X+nD$ and sending block $Y+pE$ with direction $v$, put $e=X-Y$. The hit equation is $e+nD=pE+hv$, $h\in\Z_{>0}$. If $\Delta=\det(E,v)\ne0$, Cramer's rule gives
\begin{equation}\label{eq:cramer}
 p=\frac{\det(e+nD,v)}\Delta,\qquad
 h=\frac{\det(E,e+nD)}\Delta .
\end{equation}
The two divisibility requirements are linear congruences in $n$ modulo $|\Delta|$, combined by the generalized Chinese remainder theorem (CRT). The allowed index bounds and $h\ge1$ are affine inequalities. Thus a given sending block contributes either nothing or the indicator of a single residue class on a bounded or half-infinite index interval. A singleton sender is treated by the determinant equation $\det(e+nD,v)=0$, time-coordinate hop congruence, and $h\ge1$. Parallel nonsingleton cases are rejected by the verifier; the retained certificates never require the unimplemented case.

Partition receiver indices at all lower endpoints and all finite upper endpoints plus one. On each piece the active residue classes are fixed. Let $Q$ denote the least common multiple of their moduli. It suffices to count the odd reads in the first $Q$ positions of the piece (or the entire piece if shorter). Indeed its parity pattern is periodic with a divisor of $Q$ until an endpoint is crossed. Rather than enumerating these positions, use
\[
 f_1\oplus\cdots\oplus f_t=\frac{1-\prod_{j=1}^t(1-2f_j)}2 .
\]
Each product is an intersection of congruence classes, counted by CRT and differences of floors. If the sum of the odd-read indicators is zero for a proposed white, or the tested length for a proposed black, all reads in the interval are established. The last interval may be infinite.

\subsection{Candidate generation by exact jumps}
Begin with hypothesized $r$-cycle words containing one black each. Test the trial tails against frozen earlier blocks and the other trial tails by the preceding method. If there is a mismatch, use binary search by the parity count on the earliest failing piece to find the first incorrect index, and select the earliest event time of all bad reads. Every event strictly before this time has been verified for the trial continuation; freeze them into finite truncated blocks. At the selected time calculate the actual parity using strictly preceding emissions, correct the read and restart a trial tail. Positive hops ensure that this correction does not change the verified earlier prefix. Repeated corrections with a closed translated pattern can be used to propose an outer periodicity. The search is a generator of candidate records only; there is no termination claim for unbounded parameters. The proof of any retained result is the subsequent check of the complete prefix and infinite tails.

\subsection{Nested macroperiods}
A C-tail block in a giant period is of the form
\[
 R(a,n)=X+aD+nG,\qquad 0\le a<N_R,\quad n\ge0 ,
\]
where even the finite inner-index bound can be enormous, but there are only $2r+1$ blocks per macroperiod. If the source is also a C block with the same outer drift $G$, a possible intersection must satisfy
\[
 (n-q)\det(G,v)=-\det(X-Y,v)-a\det(D,v)+p\det(E,v),
\]
where $p,q$ are its inner and outer indices. Bounding the right side over both finite inner-index intervals gives an integer interval for $n-q$; the denominator is required to be nonzero. For every C-to-C pairing in the retained certificates the interval is empty or contains only zero. Thus same-macroperiod contributions reduce to one-index blocks and every other macroperiod intersection is excluded.

For a prefix or A sender, \eqref{eq:cramer} gives affine congruences and inequalities in $(a,n)$. Eliminate $n$ from the inequalities by comparing real lower and upper bounds, yielding a necessary interval for $a$. For the two congruences
\[
 \beta_i n+f_i(a)\equiv0\pmod d,\quad i=1,2
\]
put $g=\gcd(\beta_1,\beta_2,d)$ and choose $u,v,w$ with $u\beta_1+v\beta_2+wd=g$. Writing $Q(a)=-uf_1(a)-vf_2(a)$, the congruences are solvable in $n$ iff
\[
 g\mid Q(a),\qquad \beta_i Q(a)+g f_i(a)\equiv0\pmod{gd},\quad i=1,2 .
\]
Combine these into a necessary bounded arithmetic progression of inner indices. Singleton senders instead have a linear equality and a hop congruence, projected by substitution or single-congruence elimination. For each retained candidate inner index the original congruences and inequalities in $n$ are solved exactly. The code rejects if the number of candidate indices exceeds its finite guard, rather than omitting any. All retained cases pass. This gives exact outer-index contributions at the exceptional inner phases. The other phases only require the same-macro parity. Each piece is checked by the one-index parity count. For C-to-A rays, interchange sender and receiver roles in the projection; an empty necessary projection proves absence. The retained cases have no such possible rays.

Earlier finite prefix reads are verified with all prefix emissions; all infinite tail start events are after the cut time, so no tail emission can reach the prefix. The A tail reads are verified against the prefix and itself and the C-to-A exclusion. Thus every read of the candidate is checked, not merely the first macroperiod.

\subsection{Independent geometry and all-offset reduction}\label{sec:offset}
The verification-only program \texttt{verify\_saved.js} replays compressed update words using the stored bits and \eqref{eq:move}, without calling the trial-tail generator. It checks the seed-connected geometry, all block multiplicities, emission directions, frame updates, within-cycle positions, cycle translations, finite prefix counts and cut times. For macroperiods it checks the low whites, repeated high phases, final flip, subsequent frame and outer translation. It then reruns the exact ray tests on the saved records. An additional affine matching audit for ordinary tails checks unique predecessors and successors except for the two seeds.

For two ants with $k\pmod{M_r}\notin\K_{c,r}$, Theorem~\ref{thm:multi} already proves no interference. For a positive representative $k_0$ in $\K_{c,r}$, increasing the offset to $k_0+zM_r$ translates its reference trajectory by $zD_0$ and prepends $z$ earlier isolated A cycles. At the translated initial A event the old stationary ray changes white at frame zero to black at frame $2r$; both transitions produce frame $2$ and the same successor. The translated origin's stationary emission is replaced by the earlier stationary ray, with exactly the same future hits, since the displacement is an integer number of its hops. The initial translated seed's new black emission and the preceding cycles' nonstationary emissions are the only additional rays.

For all $z\ge1$, after translating back these additional rays are a subset of the phase types with bases $0$ (black frame $2r$) and $P_j-D_0$ ($1\le j<r$, frame $2j$), common drift $-D_0$ and nonnegative emitter-cycle indices. The finite certificate checks that this overcover has \emph{no} intersections with the candidate receive families. Absence is a sufficient test proving that every translated continuation holds for $z\ge0$. The prefix before the translated seed is isolated because C starts strictly later. If the test for $k_0$ fails, verify $k_0$ individually and apply the same test at $k_0+M_r$. A successful test there covers every larger positive representative of the class. Nested receive blocks use the same necessary-projection exclusion. The saved-certificate verifier checks coverage of every exceptional residue by one or by these two representatives. In this manner a finite number of checks yields an all-positive-offset result, not a finite scan extrapolated to infinity.

\section{Classification at \texorpdfstring{$c=6$}{c=6} and certificate results}\label{sec:class}
\begin{theorem}[All positive offsets for a finite parameter range]\label{thm:class}
For $c=6$ and every integer $2\le r\le25$, all $k\in\Z_{>0}$ in the two-ant initialization of Section~\ref{sec:multi} are covered by verified eventual drift paths. Outside $\K_{6,r}$ they have the common displacement $M_rU_{r+1}$ and least read period $r$ each. Inside the exceptional residues, the certificates comprise ordinary tails of least read period $r$ each, the giant paths described in Theorem~\ref{thm:giant}, and the following two macroperiods:
\[
 \begin{split}
 r&=23,\quad k_0\in\{1372105,\ 71631910823277454\},\quad k=k_0+zM_{23},\\
 P&=2131304283618267242612843,\qquad z\in\Z_{\ge0}.
 \end{split}
\]
For the first of these two residues C has the giant period, A the simple period; for the second these roles are reversed. The simple ant's displacement is $M_{23}U_{-70}$, and the giant path displacement is
\[
 M_{23}(U_{-64}+L_{23}U_{-62}),\qquad L_{23}=92665403635576836635340 .
\]
The full per-residue list of ordinary tail drifts and prefix lengths is in the supplementary data.
\end{theorem}
\begin{proof}[Certificate verification of Theorems~\ref{thm:giant} and \ref{thm:class}]
Use the verification and offset reduction of Section~\ref{sec:cert}. At $c=6$ there are $178$ exceptional residues over $r=2,\ldots,25$ (Table~\ref{tab:coverage}). Five exhibit macroperiods: the family at $r=9,15,21$, and the two residues at $r=23$. The remaining representatives, including the $27$ additional representatives required for the extra-ray tests, have $200$ ordinary certificates in total. The supplementary file \texttt{saved\_extended\_audit.json} records the coverage checks. Each ordinary tail returns in $r$ reads with one black; its translation is $M_rU_g$ for some integer $g$, as listed in the data. Its least read period is $r$.

For $r=23$ the ordinary trial-tail search initially exceeded its 150-correction limit at the two offsets; this was not evidence of nonperiodicity. A repeating corrected segment with translated coordinates was recognized, and the nested-block audit proves its continuation from a much shorter prefix. The shape is \eqref{eq:word} with $r=23$, $L=L_{23}$, and the macroperiod frame labels shifted by $-88$. The geometry replay verifies the displacement and the $r+1$ exceptional gap, proving least read period. The extra-ray audit proves continuation for the whole residue class. The two originally unresolved searches are included as historical records, not as unverified conclusions.

For Theorem~\ref{thm:giant}, each of the $90$ pairs $(c,m)$ has a certificate with $21m+4$ finite prefix blocks, $r$ simple A-tail blocks, and $2r+1$ nested C-tail blocks. The complete parity check, independent geometry replay, word-shape and translation checks, and extra-ray tests all pass. Their shape is \eqref{eq:word}; the translation checks verify $D_A,G$ in \eqref{eq:macro} and the exceptional black gap proves the least period. The extra-ray overcover is empty for every retained case, proving all $k=M_m+zM_r$. Every read at every nonnegative tail index is covered by the arithmetic partition and the causal uniqueness argument. This proves the two computer-assisted theorems.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrr@{\qquad}rrrrr}
\toprule
$r$&$|\K|$&Ord.&Macro&Extra&$r$&$|\K|$&Ord.&Macro&Extra\\
\midrule
2&0&0&0&0&14&6&7&0&1\\
3&2&3&0&1&15&14&16&1&3\\
4&0&0&0&0&16&8&8&0&0\\
5&2&3&0&1&17&10&11&0&1\\
6&2&3&0&1&18&8&10&0&2\\
7&6&7&0&1&19&14&15&0&1\\
8&0&0&0&0&20&6&7&0&1\\
9&4&5&1&2&21&14&16&1&3\\
10&6&7&0&1&22&18&19&0&1\\
11&10&11&0&1&23&22&21&2&1\\
12&2&3&0&1&24&6&7&0&1\\
13&6&7&0&1&25&12&14&0&2\\
\bottomrule
\end{tabular}
\caption{All-offset coverage for $c=6$. Ord.\ and Macro count verified ordinary and giant representatives; Extra counts ordinary representatives $k_0+M_r$ (already included in Ord.). Nonexceptional residues, including every offset when $|\K|=0$, follow analytically.}
\label{tab:coverage}
\end{table}

\paragraph{Magnitude of transients.}
For $c=6,r=11,k=1189$, the certified entry into the ordinary tail for C is after $61,356,204,553,900,621,558,566,159,976,569,029,728$ reads; its translation is $M_{11}U_{-10}$ per $11$ reads, while A's is $M_{11}U_{-56}$. This is the cut index in one certificate, not an asserted shortest transient. Large finite transients and large least eventual periods are distinguished.

\paragraph{Verification and reproducibility.}
A cold replay from the saved records verifies all $200$ ordinary records and all $90$ general-boost macroperiod records plus the two additional $r=23$ cases. The extended $c=6$ suite also checks the nine general-family records (and one duplicate $r=21$ record); these are not counted as new examples. The ordinary records comprise $35{,}035$ event blocks, $35{,}044$ read intervals and $72{,}322$ forward/backward geometry intervals. The $90$ general-boost records comprise $30{,}150$ blocks and $30{,}240$ read intervals. All checks passed.

Independent arithmetic regression tests support the implementation: a Python recurrence enumerates $5{,}759{,}600$ phase pairs across $c=3,\ldots,12$, $r=2,\ldots,120$, finding $25{,}490$ hits and no discrepancy with the analytic criterion. The two-index projection test compares the algorithm to direct enumeration on $2{,}451$ fixed-seed finite inputs ($444{,}819$ receiver points, $3{,}529$ hits) without discrepancies. These are finite regressions, not substitutes for the determinant/CRT and parity proof of an entire trajectory. The supplementary verifier uses the same exact ray predicate routines as the generator; its independent replay concerns the stored-word geometry, coverage and parity rechecking. It is not a formally verified theorem-prover implementation.

\section{Discussion and open problems}
The Lucas sequence enters at two distinct levels: it is the sum of consecutive boosted unit steps, and strong divisibility constrains integral timelike hops between periodic phases. This yields an analytic list of resonance pairs for every integer turn and boost parameter, including the restrictive universal noninterference cases $r=2,4,8$. In contrast, the giant periods are established by combining translation synchronization with exact infinite-tail verification. Their expression grows exponentially in $m$ at fixed $\alpha>0$. Read periods must not be interpreted as elapsed time in a single coordinate frame or periodicity of the full memory state.

\begin{conjecture}\label{conj:giant}
The conclusion of Theorem~\ref{thm:giant} holds for every integer $c\ge3$ and odd integer $m\ge3$ with $r=3m$, including all offsets $M_m+zM_r$, $z\ge0$.
\end{conjecture}
Theorems~\ref{thm:first} and \ref{thm:second} settle the initial two physical scatterings for this family. Equations~\eqref{eq:X0}--\eqref{eq:N} and Lemma~\ref{lem:sync} give later candidate locations and synchronization, and Lemma~\ref{lem:self} settles intrinsic inter-macroperiod self-interference. A proof of the conjecture still needs exclusion or controlled cancellation of competing rays, especially between $X_2$ and $X_4$ and from preceding transient memory and the other ant in the eventual stage. No induction for arbitrary giant periods is inferred from the finite parameter grid. Complete classification at general $c,r$, more deeply nested read words, and non-collinear many-ant scattering remain open. These questions concern the present event model; no new theorem about the ordinary planar Langton ant or any physical material is asserted.

\paragraph{Data and code availability.}
The full exact integer records, verification-only and regeneration scripts, submission audit and prerequisites are available at \url{https://github.com/daesaka/langton-event-ant-verification}. Verify the SHA-256 manifest before running the replay commands in the archive's README. The computation requires Node.js with BigInt and Python 3, without external libraries. The submission audit replayed the extended certificates and all ten boost groups against their saved results; the 5,759,600-case resonance regression and the two-index projection regression were also rerun.

\paragraph{AI assistance.} The human contributor directed the investigation and revisions. Generative AI (ChatGPT) was used extensively in mathematical derivations, literature checking, implementation, verification and preparation of the text. The text is primarily AI-generated. No independent human verification, external peer review or proof-assistant formalization is claimed.


\begin{thebibliography}{9}
\bibitem{langton} C. G. Langton, Studying artificial life with cellular automata, \emph{Physica D} \textbf{22} (1986), 120--149. \href{https://doi.org/10.1016/0167-2789(86)90237-X}{doi:10.1016/0167-2789(86)90237-X}.
\bibitem{complexity} A. Gajardo, A. Moreira and E. Goles, Complexity of Langton's ant, \emph{Discrete Applied Mathematics} \textbf{117} (2002), 41--50. \href{https://doi.org/10.1016/S0166-218X(00)00334-6}{doi:10.1016/S0166-218X(00)00334-6}.
\bibitem{symbolic} A. Gajardo, A symbolic projection of Langton's Ant, \emph{Discrete Models for Complex Systems} (DMCS'03), DMTCS Proceedings AB (2003), 57--68. \href{https://doi.org/10.46298/dmtcs.2312}{doi:10.46298/dmtcs.2312}.
\bibitem{multiant} O. Beuret and M. Tomassini, Behaviour of multiple generalized Langton's ants, in \emph{Artificial Life V}, MIT Press (1997), 45--50. \href{https://citeseerx.ist.psu.edu/document?doi=1bd77e59d60852dd135b541fa41b4492713c461b&repid=rep1&type=pdf}{Author manuscript}.
\bibitem{arrighi} P. Arrighi, S. Facchini and M. Forets, Discrete Lorentz covariance for quantum walks and quantum cellular automata, \emph{New Journal of Physics} \textbf{16} (2014), 093007. \href{https://doi.org/10.1088/1367-2630/16/9/093007}{doi:10.1088/1367-2630/16/9/093007}.
\bibitem{mcdaniel} W. L. McDaniel, The G.C.D. in Lucas sequences and Lehmer number sequences, \emph{Fibonacci Quarterly} \textbf{29} (1991), 24--29. \href{https://doi.org/10.1080/00150517.1991.12429452}{doi:10.1080/00150517.1991.12429452}.
\end{thebibliography}
\end{document}